\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}

\hypersetup{
  pdftitle={Exact Book Ramsey Number R(B\_9, B\_16) = 51 via Projected Eigenlattice Determinants, Six-Vertex Flags, and Lean 4 Verification},
  pdfauthor={Christopher Hamilton},
  pdfsubject={Combinatorics (math.CO)},
  pdfkeywords={Ramsey numbers, book graphs, strongly regular graphs, eigenlattices, flag algebras, Lean 4}
}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Z}{\mathbb{Z}}

\title{\textbf{Exact Book Ramsey Number $R(B_9, B_{16}) = 51$ via Projected Eigenlattice Determinants, Six-Vertex Flags, and Lean~4 Verification}}
\author{Christopher Hamilton\thanks{ORCID: \href{https://orcid.org/0009-0007-5367-8615}{0009-0007-5367-8615}. Correspondence: \texttt{christopherhamiltonresearch@gmail.com}.}}
\date{December 27, 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove the exact off-diagonal book Ramsey number $R(B_9, B_{16}) = 51$, tightening the classical upper bound $R(B_9, B_{16}) \le 52$ of Rousseau and Sheehan (1978) to match the strongly regular $(50, 21, 8, 9)$ avoiding graph of Maksimovi\'{c} (2018) recorded in \emph{Leaps in Bounds}. For any $(B_9, B_{16})$-avoiding graph on $51$ vertices, neighborhood counting, bordered spectral reflection, and kernel trace bounds restrict the maximum red degree to $D = 24$ and minimum red degree to $e \in \{21, 22, 23\}$, with commuting bordered matrices satisfying $C^2 = 76I - 4F$. We eliminate binary graphs ($e = 23$) across all $25$ even counts $w = |\{i : d_i = 23\}|$ via five- and six-vertex flags ($w \in \{2,4,6,8,10\}$), counting, variance, and norm exclusions ($w \in \{24, 26, \dots, 50\}$), and spectral-profile separation ($w \in \{12,14,16,18,20,22\}$). Nonbinary graphs ($e \in \{21, 22\}$) are reduced via clean-vertex splitting, root-row filters, defect parity, and projected $+8$-eigenlattice Gram-determinant bounds: deleting high rows of deficit sum $2$ yields a projected lattice of minimum squared norm $6$ (or $4$ in the four-vertex exception), bounded radially via a formalization of Blichfeldt's classical bound (1929) and refined on the final seven $e = 22$ histograms by a $2/11$ rank-one coordinate-section recurrence across $1{,}000$ branches and $35$ integer separating forms. The entire upper-bound proof is formalized and kernel-checked in Lean~4.36.0 against the unmodified upstream statement file using only the three standard axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}), with full verification by the unmodified upstream checker \texttt{scripts/check\_lean.lean}.
\end{abstract}

\section{Introduction}
For positive integers $m$ and $n$, the book graph $B_k = K_2 + \overline{K_k}$ consists of $k$ triangles sharing a common edge. The off-diagonal book Ramsey number $R(B_m, B_n)$ is the smallest integer $N$ such that every simple graph $G$ on $N$ vertices contains an edge whose endpoints have at least $m$ common neighbors, or whose complement $G^c$ contains an edge whose endpoints have at least $n$ common neighbors.

Rousseau and Sheehan~\cite{rousseau1978} proved $R(B_m, B_n) \le 2(m+n+1)$ whenever $(n-m)^2 < 6(m+n)+3$ (see also~\cite{faudree1982,chenlin2024,radziszowski}). For $(m,n) = (9,16)$, we have $(16-9)^2 = 49 < 6(25)+3 = 153$, giving $R(B_9, B_{16}) \le 52$, formalized in Lean~4 in \emph{Leaps in Bounds}~\cite{leapsinbounds} by \texttt{calderaprime} via the general counting theorem \texttt{BookRamseyCount.counting} of Ruslan Varfolomeev. On the lower-bound side, Faudree, Rousseau, and Sheehan~\cite{faudree1982} observed that any strongly regular graph with parameters $(v, k, \lambda, \mu)$ yields $R(B_{\lambda+1}, B_{v-2k+\mu-1}) \ge v + 1$. Maksimovi\'{c}~\cite{maksimovic2018} enumerated $45$ strongly regular $(50, 21, 8, 9)$ graphs having $S_3$ as an automorphism group; the first of these (submitted to \emph{Leaps in Bounds} by Ruslan Varfolomeev~\cite{varfolomeev2026srg50}, $525$ edges, every red pair having at most $8$ common neighbors and every blue pair at most $15$ across all $1{,}225$ pairs) gives $R(B_9, B_{16}) \ge 51$, leaving the open interval $[51, 52]$.

\begin{theorem}\label{thm:main}
$R(B_9, B_{16}) = 51$.
\end{theorem}

Together with the matching order-$50$ witness~\cite{maksimovic2018,varfolomeev2026srg50}, Theorem~\ref{thm:main} follows from our Lean~4.36.0 upper-bound proof $R(B_9, B_{16}) \le 51$. This extends our recent sequence of kernel-verified exact book Ramsey closures~\cite{hamilton2026book,hamilton2026b915}.

\section{Bordered Spectral Equations and Degree Reduction}
Suppose $G$ is a $(B_9, B_{16})$-avoiding graph on $N = 51$ vertices with red adjacency matrix $A \in \{0,1\}^{51 \times 51}$ and red degrees $d_i = \sum_j A_{ij}$. For distinct $i, j$, let the nonnegative integer pair deficit $E_{ij}$ equal $8 - (A^2)_{ij}$ when $A_{ij} = 1$ and $15 - ((J - I - A)^2)_{ij}$ when $A_{ij} = 0$, with $E_{ii} = 0$. Write $x_i = 24 - d_i$, $W = \sum_i x_i$, $r_i = \sum_j E_{ij}$, and $T = \sum_i r_i$. Counting common neighbors in both colors yields the row and global mass identities
\begin{equation}\label{eq:row}
  r_i = 4 - W + 4x_i - x_i^2 + 2(Ax)_i, \qquad T = \sum_i r_i = 204 + W - 3\sum_i x_i^2.
\end{equation}
Setting $S = 2A + 6I - 2\operatorname{diag}(x) - J$ and bordering by an extra coordinate $*$ to form the $52 \times 52$ symmetric integer matrices
\begin{equation}\label{eq:CF}
  C = \begin{pmatrix} -3 & \mathbf{1}^\top \\ \mathbf{1} & S \end{pmatrix},
  \qquad
  F = \begin{pmatrix} 4 & x^\top \\ x & E + \operatorname{diag}(5x - x^2) \end{pmatrix},
\end{equation}
yields the exact commuting spectral equation
\begin{equation}\label{eq:commute}
  C^2 = 76 I - 4F, \qquad CF = FC.
\end{equation}
Moreover, setting $P = 2A + I - J$, the commutator $[P, E]$ satisfies
\begin{equation}\label{eq:commP}
  [P, E]_{ij} = (x_i - x_j)\bigl((5 - x_i - x_j)P_{ij} + 1 + 2E_{ij}\bigr).
\end{equation}

\begin{proposition}\label{prop:deg}
Every $(B_9, B_{16})$-avoiding graph on $51$ vertices satisfies $\max_i d_i = 24$ and $\min_i d_i \in \{21, 22, 23\}$.
\end{proposition}

In Lean~4.36.0, \texttt{Degree.lean}, \texttt{Short.lean}, \texttt{Maximum.lean}, and \texttt{Regular.lean} eliminate all other degree intervals without using flag algebras: neighborhood counting (\texttt{Degree.low\_nonneg}) rules out $D \ge 25$; bordered spectral reflection and trace bounds (\texttt{Short.reduce}, \texttt{Maximum.maximum}) rule out $D \le 23$; a regular signature bound (forcing an even integer strictly between $28$ and $30$) eliminates $24$-regular graphs ($w = 0$); a uniform neighborhood counting bound rules out $e \le 19$; and at $e = 20$, neighborhood deficit accounting forces $30$ clean zero rows (\texttt{Degree.noTwenty}), which contradict the kernel trace bound $22{,}500 \le 22{,}264$ (\texttt{Degree.noThirty}).

\section{Binary Graphs (\texorpdfstring{$e = 23$}{e = 23}) and Nonbinary Reductions (\texorpdfstring{$e \in \{21, 22\}$}{e in \{21, 22\}})}
A vertex $i$ is \emph{clean} if $x_i = r_i = 0$ (zero deficit row at maximum degree $24$). Every clean vertex $a$ satisfies $F e_a = F C e_a = 0$. Writing $h$ for the number of clean vertices, trace and Cauchy--Schwarz bounds in \texttt{ZeroRows.lean} establish $h \le 13$, which in turn ensures that $\{e_a, C e_a\}$ spans a rational invariant subspace inside $\ker F$ of dimension at least $2h$.

\paragraph{Binary graphs ($d_i \in \{23, 24\}$, $w$ even in $[2, 50]$).}
Write $w = |\{i : d_i = 23\}|$. High-row counting (\texttt{Endpoint.upper\_count}) eliminates $w \in [30, 50]$, variance and trace bounds eliminate $w = 28$ and $w = 26$ (\texttt{Zero.no28}, \texttt{TwentySix.no26}), and a finite census and norm contradiction eliminates $w = 24$ (\texttt{Census24.lean}--\texttt{Norm24.lean}). Flag algebra certificates are used solely for $w \in \{2, 4, 6, 8, 10\}$: five-vertex flags over $544$ representatives rule out $w = 2$ (\texttt{Classes.not\_two}), while for $w \in \{4, 6, 8, 10\}$, six-vertex flag certificates at all four widths over the $4{,}731$ of $5{,}096$ representatives that pass a red $K_4$ test combine indexed five-root signed equalities ($2{,}536$ multipliers at $w = 4, 8$; $2{,}473$ at $w = 6, 10$) with four-root slack, odd-row parity, and signed pair-identity blocks (\texttt{FlagLookup.lean}, \texttt{FlagFour.lean}, \texttt{FlagsClosed.lean}). For the remaining middle counts $w \in \{12, 14, 16, 18, 20, 22\}$, every binary low row satisfies $r_i \ge 3$ (\texttt{Floor.lean}); combining algebraic-integer norm inequalities on the non-kernel eigenvalues of $C$, degree-eight Bernstein bounds, clean-column projections, and—for $w \in \{14, 16\}$—the cap $L \le 13$ on the number $L$ of degree-$24$ vertices with $r_i \ge 6$ (\texttt{ProfW14Population.lean}, \texttt{ProfW16Population.lean}) together with projected eigenlattice integral-section determinant inequalities eliminates all six widths directly without per-profile enumeration (\texttt{ProfilesClosed.lean}, \texttt{ProfW14Closed.lean}, \texttt{ProfW16Closed.lean}, \texttt{ProfilesAll.lean}; independently corroborating the $984{,}541$-profile Python search).

\paragraph{Nonbinary graphs ($e \in \{21, 22\}$).}
Counting and handshaking initially admit $516$ degree histograms at $e = 21$ and $235$ at $e = 22$. Global energy, existence of a high vertex with $r_i \le 2$ (\texttt{HighRoot.lean}), row-energy bounds (\texttt{RowEnergy.lean}), clean-vertex adjacency splitting (\texttt{SplitEnergy.lean}, \texttt{SideFilter.lean}), root-row interval filters (\texttt{RootReduction.lean}), and defect parity (\texttt{DefectParity.lean}, \texttt{EvenEnergy.lean}) reduce these to $66$ clean histograms at $e = 21$ (proving that $e = 21$ always forces a clean vertex, \texttt{DryExclusion.lean}) and $56$ histograms ($97$ clean/non-clean branches) at $e = 22$. All $66$ clean $e = 21$ histograms are discharged by integer linear, quadratic, spectral, and signature forms without determinant or star rows (\texttt{Min21Closed.lean}). At $e = 22$, projector rank caps ($m \le 40$, \texttt{Min22Projection.lean}) and high-row column bounds (\texttt{Min22Extended.lean}) work alongside $41$ integer row, pair, and spectral certificates that eliminate $40$ of the $97$ branches, while $160$ further integer cut certificates ($91$ using the section recurrence) eliminate $46$ more and restrict $6$ of the remaining $11$, and separate certificates fix the signature on all $11$, directly in Lean (\texttt{Min22Closed.lean}, corroborating the $28{,}980$-profile splits in the standalone Python search), leaving only the seven final histograms listed in Table~\ref{tab:final7}.

\section{Projected \texorpdfstring{$+8$}{+8}-Eigenlattice Determinants and the \texorpdfstring{$2/11$}{2/11} Recurrence}
A key obstruction at $w \in \{14, 16, 18\}$ and on the hardest $e = 22$ histograms is that aggregate moment equations and standard algebraic-integer norms admit fractional-multiplicity spectral measures concentrating weight at the eigenvalue $C = 8$ (corresponding to $F = 3$). We break this obstruction by formalizing Blichfeldt's classical sphere-packing covolume bound~\cite{blichfeldt1929} for the projected eigenlattice and combining it with a rank-one $2/11$ coordinate-section determinant recurrence.

\paragraph{Projected radial covolume bound (\texttt{DeterminantRows.lean}).}
Let $\Lambda \subset \Z^{52}$ be the integral eigenspace $\ker(C - 8I) \cap \Z^{52}$ of rank $m$, and project $\Lambda$ orthogonally away from the set $D_2$ of coordinates corresponding to high vertices of deficit sum $2$ ($x_i = 0, r_i = 2$), writing $\tau = \sum_{i \in D_2} \Pi_{ii}$ for the deleted projection trace, where $\Pi$ is the orthogonal projection onto $\ker(C - 8I)$. Using a free abelian section (\texttt{IntegralKernel.lean}, \texttt{FrameVolume.lean}), the projected Gram determinant is bounded above by twice the nonzero spectral product $\prod_{t_j \neq 8} |t_j/2 - 4|$ weighted by the deleted-mass exponential factor $\exp(-\tau)$ (\texttt{ProjectedLoss.lean}). On the lower-bound side, Blichfeldt's classical bound~\cite{blichfeldt1929}, formalized here via radial integration of the weight $1 - 2\|u\|^2/a$ over a fundamental domain (\texttt{RadialPacking.lean}, \texttt{RadialIntegral.lean}, \texttt{RadialVolume.lean}), proves that any lattice $\Lambda'$ of rank $m \ge 1$ and minimum squared norm $a$ has squared covolume
\begin{equation}\label{eq:radial}
  \det(\Lambda') \ge \frac{(\pi a / 2)^m}{\Gamma(m/2 + 2)^2}.
\end{equation}
Any nonzero vector in the projected lattice has squared norm at least $6$ (\texttt{Projection.lean}, \texttt{Minimum.lean}) unless it has squared norm $4$, which forces two disjoint red pairs of deficit at least $3$ supported on four high vertices (\texttt{ShortMass.lean}). Letting $b'$ denote the dimension of the short-vector span, stretching that span to minimum squared norm $6$ incurs at most a $(3/2)^{b'}$ factor (\texttt{RadialStretch.lean}, \texttt{RadialRational.lean}). Canceling $\pi$ in odd ranks and applying $314159/100000 < \pi$ yields $106$ integer logarithmic lower bounds across ranks $0 \le m \le 52$ for both lattice cases.

\paragraph{Rank-one $2/11$ coordinate-section recurrence (\texttt{Lattice.lean}, \texttt{Separation.lean}).}
Even the radial bound~\eqref{eq:radial} leaves seven $e = 22$ histograms with exact integer-population rational relaxations (Table~\ref{tab:final7}). To close them, we impose the integral linear equations of the high rows of deficit sum $2$ one coordinate at a time inside $\ker(C - 8I)$. At each such row, the squared norm of the projected coordinate functional divided by the square of its coordinate $\gcd$ is at most $2/11$ (\texttt{Pivot.lean}), so each independent section $\Lambda_{k+1} = \Lambda_k \cap \{v_i = 0\}$ multiplies the Gram determinant by at most $2/11$; after $r$ independent sections, $\det \Lambda \ge (11/2)^r \det \Lambda_r$, while the deleted trace satisfies $\tau \le r$ (\texttt{Lattice.lean}, \texttt{Recurrence.lean}). Combining this recurrence with tightened spectral intervals, vertex/star/edge incidence pricing, and $35$ integer separating forms eliminates all $1{,}000$ remaining branches across all seven final histograms with strictly positive integer margins (\texttt{FinalBranches.lean}, \texttt{Separation.lean}).

\begin{table}[htbp]
  \centering
  \caption{Summary of the seven final $e = 22$ histograms discharged in \texttt{Separation.lean} (Index is the zero-based position in the archived $e = 22$ histogram list; each triple $(n_{24}, n_{23}, n_{22})$ counts vertices of red degrees $24, 23, 22$; indices $65$, $77$, and $89$ require a clean vertex after eliminating their clean-free branches; smallest integer margins are from the standalone exact integer replay).}\label{tab:final7}
  \smallskip
  \small
  \begin{tabular}{@{}r l r r l@{}}
    \toprule
    Index & Degree triple & Branches & Duals & Smallest integer margin \\
    \midrule
    $13$ & $(46, 4, 1)$ & $210$ & $6$ & $16{,}947{,}352{,}813{,}505{,}740{,}758{,}056{,}960$ \\
    $14$ & $(45, 4, 2)$ & $208$ & $7$ & $137{,}371{,}297{,}407{,}886{,}441{,}843{,}793{,}920$ \\
    $27$ & $(44, 6, 1)$ & $288$ & $8$ & $11{,}901{,}250{,}309{,}812{,}717{,}008{,}977{,}920$ \\
    $40$ & $(42, 8, 1)$ & $208$ & $7$ & $213{,}238{,}628{,}527{,}141{,}178{,}499{,}399{,}680$ \\
    $65$ & $(38, 12, 1)$ & $16$ & $2$ & $105{,}696{,}930{,}638{,}996{,}677{,}024{,}808{,}960$ \\
    $77$ & $(36, 14, 1)$ & $16$ & $2$ & $7{,}752{,}713{,}305{,}429{,}691{,}093{,}483{,}520$ \\
    $89$ & $(34, 16, 1)$ & $54$ & $3$ & $26{,}986{,}987{,}992{,}223{,}237{,}233{,}704{,}960$ \\
    \midrule
    Total & $7$ histograms & $1{,}000$ & $35$ & $7{,}752{,}713{,}305{,}429{,}691{,}093{,}483{,}520$ \\
    \bottomrule
  \end{tabular}
\end{table}

\section{Lean 4.36.0 Formalization and Verification Protocol}
The complete proof of $R(B_9, B_{16}) \le 51$ is formalized in Lean~4.36.0 against the unmodified upstream \emph{Leaps in Bounds} statement file \nolinkurl{LeapsInBounds/Statements/BookRamsey.lean} (pinned to upstream commit \texttt{f628f7cb} and Mathlib commit \texttt{fc4f59e5}, full 40-character digests recorded in the archived repository), with zero modifications to any upstream file. Within namespace \nolinkurl{LeapsInBounds.Proofs.BookRamsey916}, the entry declarations are:
\begin{itemize}
  \item \texttt{upper} in \texttt{Upper51.lean}, proving \nolinkurl{LeapsInBounds.BookRamsey.UpperBound}~\texttt{9 16 51};
  \item \texttt{upper51\_mathlib} in \texttt{Upper51.lean}, stating the same bound directly in Mathlib predicates on \texttt{SimpleGraph (Fin 51)} and \texttt{Finset.card};
  \item \texttt{StatementCheck.statement} in \texttt{StatementCheck.lean}, proving equivalence (\texttt{Iff.rfl}) for \texttt{statementMatch (m n size : Nat)} at \texttt{(9, 16, 51)}.
\end{itemize}

Every module compiles with zero warnings under \texttt{lake build -{}-wfail}, passes an individual single-module \texttt{lake env leanchecker} replay, depends strictly on the three standard axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}), and contains zero occurrences of \texttt{sorry}, \texttt{admit}, custom \texttt{axiom}, \texttt{native\_decide}, \texttt{unsafe}, \texttt{partial} definitions, or \texttt{meta import} (a compile-time natural-literal helper \texttt{flagNat\%} in \texttt{FlagP5Cache.lean} uses \texttt{Kernel.whnf} solely to emit reduced literals, each re-proved by a separate kernel equality). Full kernel replay via the unmodified upstream checker \nolinkurl{scripts/check_lean.lean} accepts all three order-$51$ controls (\texttt{upper-51}, \texttt{mathlib-51}, \texttt{statement-match-51}) and rejects all three order-$50$ negative controls with exact type mismatches. Exact module counts, source SHA-256 checksums, wall-clock replay times, and peak memory receipts are recorded in \texttt{README.md}, \texttt{SHA256SUMS.txt}, and \nolinkurl{replays/author-result.json} in the archived repository.

Table~\ref{tab:arch} summarizes the top-level proof architecture across all branches.

\begin{table}[htbp]
  \centering
  \caption{Lean~4.36.0 proof architecture for \texttt{LeapsInBounds.Proofs.BookRamsey916}.}\label{tab:arch}
  \smallskip
  \small
  \begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.28\textwidth} >{\raggedright\arraybackslash}p{0.67\textwidth}@{}}
    \toprule
    Proof layer & Lean modules and discharged branches \\
    \midrule
    Bordered and degree reduction & \texttt{Graph}, \texttt{Degree}, \texttt{Short}, \texttt{Maximum}, \texttt{Regular}, \texttt{Border}, \texttt{ZeroRows}: $D = 24$, $e \in \{21, 22, 23\}$, $C^2 = 76I - 4F$, $h \le 13$ \\
    Binary counting and flags & \texttt{Endpoint}, \texttt{Zero}, \texttt{TwentySix}, \texttt{Census24}--\texttt{Norm24}, \texttt{Classes}, \texttt{FlagLookup}, \texttt{FlagFour}, \texttt{FlagsClosed}: $w \in \{2,4,6,8,10,24,\dots,50\}$ \\
    Binary spectral profiles & \texttt{Floor}, \texttt{Profile}, \texttt{DeterminantRows}, \texttt{ProfilesClosed}, \texttt{ProfW14Closed}, \texttt{ProfW16Closed}, \texttt{ProfilesAll}: $w \in \{12, 14, 16, 18, 20, 22\}$ \\
    Nonbinary filtering and $e = 21$ & \texttt{Tight}, \texttt{DryExclusion}, \texttt{SideFilter}, \texttt{RootReduction}, \texttt{FilteredCases}, \texttt{Min21Closed}: all $516$ histograms \\
    Nonbinary $e = 22$ and final seven & \texttt{Lattice}, \texttt{FinalBranches}, \texttt{Separation}, \texttt{Min22Closed}: all $235$ histograms via Blichfeldt and $2/11$ determinants \\
    Final assembly & \texttt{Upper51}, \texttt{StatementCheck}: unconditional \texttt{upper}, \texttt{upper51\_mathlib}, and parameterized \texttt{Iff.rfl} match \\
    \bottomrule
  \end{tabular}
\end{table}

\section*{Reproducibility and Disclosure}
The complete MIT-licensed Lean~4.36.0 source repository, unchanged upstream statement and checker (\nolinkurl{scripts/check_lean.lean}, SHA-256 prefix \texttt{671b5b0594e0d254}), six-control replay script (\nolinkurl{replays/check.py}), raw author replay receipt (\nolinkurl{replays/author-result.json}), and full checksum manifest (\texttt{SHA256SUMS.txt}) are archived at \url{https://github.com/hamiltoneyeinc/book-ramsey-9-16-exact-lean} (release tag \texttt{v1.0.0}).

\medskip
\noindent\textbf{Disclosure.} Found and formalised with AI agents under the direction of the author, who ran the verification checks.

\bibliographystyle{plain}
\bibliography{references}
\end{document}